\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=.92in,vmargin=.78in]{geometry}
\usepackage{xcolor,tikz,graphicx}
\newcommand{\venussign}{\tikz[baseline=-.45ex,x=1pt,y=1pt,line width=.52pt]{\draw(0,2.35) circle (2.35) (0,0)--(0,-4) (-1.6,-2)--(1.6,-2);}}
\newcommand{\mercurysign}{\tikz[baseline=-.45ex,x=1pt,y=1pt,line width=.52pt]{\draw(0,2.35) circle (2.35) (0,0)--(0,-4) (-1.6,-2)--(1.6,-2) (-2.15,6.85) arc(180:360:2.15);}}
\definecolor{inkblue}{RGB}{27,46,135}
\definecolor{rust}{RGB}{155,53,24}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\definecolor{sea}{RGB}{0,95,99}
\definecolor{mist}{RGB}{186,222,217}
\definecolor{umbra}{RGB}{53,72,92}
\definecolor{apricot}{RGB}{251,177,119}
\hypersetup{pdfstartview=FitH}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\colorlet{slate}{umbra}
\title[Copernicus's rule for Venus]{Copernicus's Rule for Venus Can Miss\\ the True Axis by Nearly 90 Degrees}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\qquad DOI\enspace\href{https://doi.org/10.5281/zenodo.25770233}{10.5281/zenodo.25770233}}
\newcommand{\degr}{^{\circ}}
\newcommand{\figcap}[2]{\par\vspace{7pt}\noindent\begin{minipage}{.97\linewidth}\small\textsc{Figure #1.} #2\end{minipage}}
\newcommand{\scan}[2]{\href{https://www.alvin-portal.org/alvin/imageViewer.jsf?dsId=ATTACHMENT-#1\&pid=alvin-record:111083}{#2}}
\begin{document}
\begin{abstract}
Can four exact observations of Venus agree on an axis almost perpendicular to the true one? Ptolemy placed an apsis midway between the mean Sun's positions at equal morning and evening elongations. Copernicus adopted the rule in 1543. J\=abir ibn Aflah had already challenged the inference from one pair. We show that even two pairs of different magnitudes can give the same false diameter on a single orbit. In a planar Copernican model the errors are dense up to $90\degr$ at each irrational rate in the stated range. A right angle is impossible, and a third distinct magnitude forces the true line. We give a four-peak example wrong by $84.54\degr$ and a test that distinguishes false pairs. We verify the sharp bound, construction and density theorem in Lean~4.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\section{What the second pair confirms}
In Book V of \emph{De revolutionibus}, Copernicus asks how observations of Venus determine the line joining the far and near apsides. He takes two occasions when Venus attains the same greatest angular distance from the mean Sun, once east of it in the evening and once west in the morning. Mark the two longitudes of the mean Sun on a circle. The midpoints of the two arcs give a diameter.

\par\medskip\begin{center}
\begin{minipage}[c]{.48\linewidth}\centering
\begin{tikzpicture}[scale=.94,font=\small]
\draw[slate!50] (0,0) circle (2.3);
\draw[sea,line width=1.3pt] (-62.875:2.30) arc(-62.875:62.875:2.30);
\draw[rust,line width=1.3pt] (117.529:2.30) arc(117.529:242.471:2.30);
\draw[slate!40,densely dotted] (0,0)--(62.875:2.3) (0,0)--(-62.875:2.3) (0,0)--(117.529:2.3) (0,0)--(242.471:2.3);
\draw[slate,thick] (-2.62,0) -- (2.62,0);
\draw[inkblue,very thick] (84.545:2.63)--(264.545:2.63);
\draw[inkblue,->] (1.20,0) arc(0:84.545:1.20);
\node[inkblue,fill=white,inner sep=1pt] at (40:.79) {$84.54\degr$};
\node[below right,slate,inner sep=2pt] at (0,-.08) {inferred};
\node[inkblue,above] at (84.545:2.63) {true axis};
\foreach \p/\z/\pos/\col in {62.875/E_1/above right/sea,297.125/M_1/below right/sea,117.529/M_2/above left/rust,242.471/E_2/below left/rust}{
\fill[\col] (\p:2.3) circle(2.2pt) node[\pos] {$\z$};}
\fill[slate] (0,0) circle(1.4pt);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.51\linewidth}\small
\centering
\begin{tabular}{@{}crr@{}}
\toprule
 & Mean Sun & Elongation\\
\midrule
\textcolor{sea}{$E_1$}&$62.87525\degr$&$45.69453\degr$\\
\textcolor{sea}{$M_1$}&$297.12475\degr$&$45.69453\degr$\\[4pt]
\textcolor{rust}{$E_2$}&$242.47068\degr$&$46.19026\degr$\\
\textcolor{rust}{$M_2$}&$117.52932\degr$&$46.19026\degr$\\
\bottomrule
\end{tabular}

\medskip\raggedright
Each pair of solar longitudes sums to $360\degr$. The shorter arcs have midpoints $0\degr$ and $180\degr$, respectively. Both pairs select the horizontal diameter.
\end{minipage}
\figcap{1}{Four constructed observations. The points mark the mean Sun at evening ($E$) and morning ($M$) maxima of Venus. Values are rounded for display. The equalities hold exactly.}
\end{center}\par\medskip

When the distances \emph{inveniantur invicem aequales} (“are found equal to one another”), Copernicus writes \emph{iam certum habemus in medio duorum ipsorum locorum Solis, Veneris summam esse vel infimam absida eccentri}, “we now know for certain that the upper or lower apsis of Venus's eccentric lies midway between those two places of the Sun” \cite[V.20, f.~160r]{C}. He introduces another pair \emph{ad maiorem huius rei affirmationem}, “for greater confirmation of this point” \cite[V.20, f.~160v]{C}. The question is how much this second pair adds.

\medskip
Reflection in the true axis and time reversal exchange the configurations if we allow a change of initial phase. Copernicus needs the converse. Figure~1 shows how it can fail twice on one orbit.
\newpage
\section{The model and the observation}
Let $t$ be mean solar longitude in radians, increasing uniformly. Take the proposed diameter as the horizontal axis. Write $(u,v)=e(\cos a,\sin a)$ for the offset at an apsis, with $e>0$. The proposed line is correct precisely when $v=0$. The unit is the radius of Earth's orbit. In the frame turning with the mean Sun, the planet relative to Earth is
\begin{equation}\label{model}
 X+iY=1+u\cos t+v\sin t+2i(v\cos t-u\sin t)+(A+iB)\exp(irt).
\end{equation}
Here $k=\sqrt{A^2+B^2}$ is the radius of the Venus orbit, and $r$ is its angular speed relative to the mean Sun. The phase is fixed once, by $A+iB$.

To recover (\ref{model}) from V.22--23, put $z=u+iv$. In fixed axes Earth is at $-\exp(it)$ and the centre of the Venus orbit is $3z/2-\overline z\exp(2it)/2$. Its small circle turns twice for one terrestrial revolution. Subtract Earth's position and multiply by $\exp(-it)$. The two centre offsets $312$ and $104$ per $10{,}000$ give $e=0.0208$ in the ancient example, with $k=0.7193$ \cite[V.21--23]{C}, \cite[Fig.~5.7]{L}. We vary the radii slightly. We keep the planar construction and take its parameters to be constant.

\par\medskip\begin{center}
\begin{tikzpicture}[scale=.96,font=\small]
\coordinate (O) at (0,0);\coordinate (C) at (4.6,.36);\coordinate (P) at (3.48,1.96);
\draw[slate!55,->] (-.2,0)--(7.5,0) node[below left] {mean Sun};
\draw[sea,thick] (C) circle (1.95305);
\draw[slate,dashed] (O)--(C);
\draw[sea,thick] (C)--(P) node[midway,right] {$k$};
\draw[inkblue,very thick] (O)--(P)--(4.69,2.642);
\draw[inkblue,->] (1.4,0) arc(0:29.39:1.4);
\node[inkblue] at (1.73,.42) {$E$};
\draw[rust,->,thick] (P)--++(-.72,1.278) node[above left] {$(-\sin E,\cos E)$};
\foreach \p/\l/\d in {C/C/above right,P/V/left,O/\text{Earth}/below}{
\fill[slate] (\p) circle(1.8pt) node[\d,inner sep=4pt] {$\l$};}
\node[align=left,anchor=west] at (7.8,1.87) {At a peak the normal\\component of the\\\emph{total} velocity vanishes.};
\node[align=left,anchor=west] at (7.8,-.62) {The centre $C$\\also moves.};
\end{tikzpicture}
\figcap{2}{The test for a maximum in rotating axes. The normal points to the side of larger elongations. A tangent to a fixed circle ignores the motion of its centre. Schematic.}
\end{center}\par\medskip

Let $0<E<\pi/2$ denote an elongation magnitude and put $s=\sin E$, $c=\cos E$. We work with $0<e\le0.03$, $0.70\le k\le0.74$, $0.60\le r\le0.65$ and $s\ge0.60$. Then $X\ge1-e-k>0$. An evening peak is a strict local maximum of the signed bearing, and a morning peak is a strict local minimum. For an evening peak the normal projection $N=cY-sX$ is zero and strictly negative at neighbouring times. This is equivalent to the angular test since $N=Xc(\tan(\arg(X+iY))-\tan E)$. For a morning peak, reflect the plane and reverse time. This replaces $(v,B)$ by $(-v,-B)$ and the morning epoch by its negative.

Put
\[
 D=s\cos t+2c\sin t,\qquad F=s\sin t-2c\cos t,
 \qquad D^2+F^2=4-3s^2 .
\]
Set $P=A\sin(rt-E)+B\cos(rt-E)$ and $V=A\cos(rt-E)-B\sin(rt-E)$. Then
\begin{equation}\label{normal}
 N=-s-uD-vF+P,\quad N'=uF-vD+rV,\quad
 N''=uD+vF-r^2P.
\end{equation}
If $N=N'=0$, we have $P\ge0.48$ since $|D|,|F|\le2$. Thus $N''\le0.12-0.36(0.48)<0$. The two equations certify a strict local maximum.
\newpage
\section{How many pairs can be misleading?}
A pair consists of an evening and a morning peak of the same magnitude. Its midpoint diameter is horizontal when the evening epoch and the negative of the morning epoch agree modulo $2\pi$. In particular, the two values of $D,F$ then coincide.

\begin{theorem}\label{limit}
Fix an orbit in the range of Section~2. For each false midpoint diameter, at most two distinct elongation magnitudes can give that diameter. Even one pair determines the true diameter if
\[
 \sin E\sin t\ne 2\cos E\cos t
\]
in coordinates measured from the proposed diameter. Both conclusions also hold for the limiting rays tangent to the orbit with the mean Sun held fixed.
\end{theorem}
\begin{proof}
At a peak, eliminate the phase from (\ref{normal}) using $P^2+V^2=k^2$. With $w=1/r^2$ this gives
\begin{equation}\label{energy}
 (s+uD+vF)^2+w(uF-vD)^2=k^2.
\end{equation}
The tangencies in V.21--22 hold the mean Sun fixed. This differs from taking a maximum in time \cite[pp.~332--338]{J}. A fixed-circle tangent gives the same equation with $w=0$, because the perpendicular distance of its centre from the ray is $k$. The reflected morning equation changes $v$ to $-v$. Subtraction gives
\[
 4vF\{s+uD(1-w)\}=0 .
\]
The last factor is positive since $0\le w\le3$ and $|uD|\le0.06$. If $v\ne0$ we must therefore have $F=0$. This proves the single-pair test.

Now $D^2=4-3s^2$. Set $x=s^2$, $p=1-3(u^2+wv^2)$ and $q_0=4(u^2+wv^2)-k^2$. Equation (\ref{energy}) becomes $px+q_0=-2usD$. Hence every misleading magnitude satisfies
\begin{equation}\label{poly}
 (px+q_0)^2-4u^2x(4-3x)=0 .
\end{equation}
Its leading coefficient is $p^2+12u^2>0$ since $p\ge 1-12(0.03)^2>0$. The same quadratic applies to every pair. Distinct acute magnitudes give distinct values of $x$, so there can be at most two. Squaring can only enlarge the set of candidates.
\end{proof}

\medskip
\noindent\textit{What does the separation tell us?}
The unsquared equation gives a useful quantitative constraint. Write $s_j=\sin E_j$ and $D_j=D(E_j,t_j)$. Subtracting and using $|D_j|\le2$ gives
\[
 p|s_1-s_2|(s_1+s_2)=2|u|\,|s_1D_1-s_2D_2|
 \le4|u|(s_1+s_2).
\]
If the acute error of the proposed line is $\alpha$, then
\[
 p|\sin E_1-\sin E_2|\le4e\cos\alpha.
\]
For a given eccentricity $e$, the measured separation thus bounds the error regardless of the revolution counts. In particular, a right angle would require equal magnitudes.

\medskip
\noindent\textit{What is lost at an exceptional pair?}
When $F=0$, the linear term $vF$ disappears. In the tangent problem, the equation then loses all dependence on the vertical component of the offset. In the moving problem the term $wv^2D^2$ remains. Merely solving the quadratic would still leave four unknown planetary phases. To show that the bound is sharp, we must realise the phases with a single clock.

\medskip
\newpage
\noindent\textit{What gives a false pair away?}
Allow the initial phase to vary. Equation (\ref{energy}) then describes how the possible peak height changes with solar longitude. We call this curve the \emph{envelope}. Its slope compares neighbouring possible peaks. The derivative of the actual bearing in time vanishes at each peak.

\begin{proposition}\label{trend}
On one orbit in the range of Section~2, let an evening peak and a morning peak have the same magnitude $E$.
\begin{enumerate}
\item[(a)] If their midpoint diameter is false, the evening mean Sun is ahead of the morning mean Sun by $2\arctan(2\cot E)$, modulo $2\pi$.
\item[(b)] The midpoint diameter is false if and only if the two envelope slopes, each taken in the direction of increasing solar longitude, have the same strict sign.
\end{enumerate}
\end{proposition}
\begin{proof}
For a false diameter $F=0$ by Theorem~\ref{limit}, so $\tan t=2\cot E$ and $t\equiv\arctan(2\cot E)$ modulo $\pi$. The evening longitude is $t$ and the morning longitude is $-t$. Their difference $2t$ is therefore fixed modulo $2\pi$, which proves (a).

For (b), write $G(E,t)$ for the left side of (\ref{energy}). Since $\partial_tD=-F$ and $\partial_tF=D$,
\[
 \partial_tG=-2(uF-vD)\{s+(1-w)(uD+vF)\}.
\]
Here $|uD+vF|\le 2e\le0.06$ and $|1-w|\le2$, so the last factor is at least $0.48$. Equation (\ref{energy}) gives $s+uD+vF\le k$. Hence $s\le0.80$ and $c\ge0.60$. The vector $(\partial_ED,\partial_EF)$ has squared length $c^2+4s^2\le4$, so
\[
 \partial_EG\ge 2(0.54)(0.54)-2(3)(0.06)^2>0 .
\]
The implicit function theorem gives a local envelope. Its derivative $-\partial_tG/\partial_EG$ has the sign of $uF-vD$. For the morning, reflection replaces $v$ by $-v$ and reverses the direction in which longitude is counted. The morning slope has the sign of $-(uF+vD)$.

If the diameter is false, then $v\ne0$, $F=0$ and $D^2=4-3s^2>0$. Both signs are that of $-vD$, so the two trends agree. If the diameter is true, then $v=0$. The signs are those of $uF$ and $-uF$, so the trends are opposite or both derivatives vanish.
\end{proof}

\par\medskip\begin{center}
\begin{tikzpicture}[x=.193cm,y=.030cm,font=\footnotesize]
\begin{scope}[shift={(0,0)}]
\node[above] at (0,50) {\textbf{True line}};
 \foreach \y in {-40,0,40}{
 \draw[slate!27] (-15,\y)--(15,\y);
 \node[left,slate] at (-15,\y) {$\y'$};}
 \draw[slate!50,dotted] (0,-46)--(0,46);
 \foreach \x in {-15,0,15}{\node[below,slate] at (\x,-46) {$\x\degr$};}
\draw[sea,very thick] plot coordinates {(-15,-39.10078) (-14,-36.67376) (-13,-34.21801) (-12,-31.73417) (-11,-29.22294) (-10,-26.68500) (-9,-24.12106) (-8,-21.53184) (-7,-18.91809) (-6,-16.28055) (-5,-13.62000) (-4,-10.93722) (-3,-8.23301) (-2,-5.50818) (-1,-2.76356) (0,0.00000) (1,2.78165) (2,5.58052) (3,8.39572) (4,11.22635) (5,14.07151) (6,16.93027) (7,19.80170) (8,22.68485) (9,25.57875) (10,28.48244) (11,31.39494) (12,34.31525) (13,37.24238) (14,40.17531) (15,43.11302)};
\draw[rust,thick,dashed] plot coordinates {(-15,43.11302) (-14,40.17531) (-13,37.24238) (-12,34.31525) (-11,31.39494) (-10,28.48244) (-9,25.57875) (-8,22.68485) (-7,19.80170) (-6,16.93027) (-5,14.07151) (-4,11.22635) (-3,8.39572) (-2,5.58052) (-1,2.78165) (0,0.00000) (1,-2.76356) (2,-5.50818) (3,-8.23301) (4,-10.93722) (5,-13.62000) (6,-16.28055) (7,-18.91809) (8,-21.53184) (9,-24.12106) (10,-26.68500) (11,-29.22294) (12,-31.73417) (13,-34.21801) (14,-36.67376) (15,-39.10078)};
\fill[inkblue] (0,0) circle(1.45pt);\end{scope}
\begin{scope}[shift={(39,0)}]
\node[above] at (0,50) {\textbf{False line}};
 \foreach \y in {-40,0,40}{
 \draw[slate!27] (-15,\y)--(15,\y);
 \node[left,slate] at (-15,\y) {$\y'$};}
 \draw[slate!50,dotted] (0,-46)--(0,46);
 \foreach \x in {-15,0,15}{\node[below,slate] at (\x,-46) {$\x\degr$};}
\draw[sea,very thick] plot coordinates {(-15,39.48602) (-14,36.84412) (-13,34.20033) (-12,31.55541) (-11,28.91013) (-10,26.26522) (-9,23.62144) (-8,20.97954) (-7,18.34026) (-6,15.70434) (-5,13.07250) (-4,10.44548) (-3,7.82400) (-2,5.20879) (-1,2.60055) (0,0.00000) (1,-2.59216) (2,-5.17522) (3,-7.74849) (4,-10.31129) (5,-12.86292) (6,-15.40272) (7,-17.93001) (8,-20.44412) (9,-22.94440) (10,-25.43019) (11,-27.90084) (12,-30.35572) (13,-32.79419) (14,-35.21563) (15,-37.61940)};
\draw[rust,thick,dashed] plot coordinates {(-15,42.54754) (-14,39.70250) (-13,36.85429) (-12,34.00394) (-11,31.15248) (-10,28.30092) (-9,25.45029) (-8,22.60158) (-7,19.75580) (-6,16.91395) (-5,14.07702) (-4,11.24597) (-3,8.42179) (-2,5.60544) (-1,2.79786) (0,0.00000) (1,-2.78721) (2,-5.56284) (3,-8.32598) (4,-11.07575) (5,-13.81124) (6,-16.53159) (7,-19.23593) (8,-21.92340) (9,-24.59318) (10,-27.24444) (11,-29.87636) (12,-32.48816) (13,-35.07904) (14,-37.64823) (15,-40.19499)};
\fill[inkblue] (0,0) circle(1.45pt);\end{scope}
\node at (19.5,-76) {Change in mean solar longitude};
\end{tikzpicture}
\figcap{3}{Changes in peak height along the evening (solid) and morning (dashed) envelopes. At left $t=140\degr$, $v=0$, $u=0.0208$, $k=0.7193$. At right we use the first pair from Section~4. Both plots use $r=0.62552$. Each origin is the height at the reference longitude.}
\end{center}\par\medskip
\noindent\textit{The simple eccentric.}
Copernicus states the rule for an ``eccentric'' two chapters before he introduces the small circle. For a fixed eccentric circle, replace the coefficient $2$ by $1$ in the definitions of $D$ and $F$. Then $D=\sin(t+E)$, $F=-\cos(t+E)$ and $D^2+F^2=1$. The derivatives of $D$ and $F$ keep the same form, and the proofs above apply. At a false pair (\ref{energy}) reduces to $s=\sqrt{k^2-wv^2}\mp u$, which again allows two magnitudes at most. The condition $F=0$ now says that the line of sight to Venus is perpendicular to the inferred diameter. The lead in (a) becomes $\pi-2E$.

\newpage
\section{Making the four peaks occur on one orbit}
\begin{theorem}\label{counter}
There is a single orbit in the range of Section~2 with two pairs of distinct magnitudes giving the same midpoint diameter. Its error lies strictly between $84.535\degr$ and $84.545\degr$.
\end{theorem}
\begin{proof}
Set $r=0.62552$ exactly. Choose $\ell,b$ and define $E_1,E_2$ by
\[
 E_1=r\ell+0.03536\pi,\quad E_2=rb+0.03952\pi,\quad
 F(E_1,\ell)=F(E_2,b)=0 .
\]
Here $F(E,t)$ displays both arguments explicitly.

For reproducibility, the following intervals are in radians. In each row substitution into $F$ gives a negative value at the left endpoint and a positive one at the right.
\[
 \begin{array}{ccl}
 \ell &\in& [1.09738009749,\ 1.09738009949],\\
 b &\in& [1.09031897156,\ 1.09031897356].
 \end{array}
\]
Continuity gives the roots. The bounds imply $0.71562<\sin E_1<0.71563$ and $0.72164<\sin E_2<0.72165$. Write $s=\sin E_1$, $S=\sin E_2$, $d=D(E_1,\ell)$ and $g=D(E_2,b)$. Choose the following epochs, leaving all revolutions in the clock.
\par\medskip\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
& Evening $t$ & Reflected morning $T$ (actual time $-T$)\\
\midrule
First pair & $\ell+68\pi$ & $\ell+68\pi$\\
Second pair & $b-79\pi$ & $b+231\pi$\\
\bottomrule
\end{tabular}
\end{center}\par\medskip
Within each row $T$ and $t$ agree modulo $2\pi$. At both first-row epochs $D=d$, and at both second-row epochs $D=-g$. Throughout, $F=0$. Put $q=(97-155r)\pi$. By the choice of constants in $E_1,E_2$, the phases $rt-E$ and $rT-E$ reduce modulo $2\pi$ to
\[
 (\pi/2,\pi/2),\qquad (\pi/2+q,\pi/2-q),
\]
respectively. This is why the integer counts matter. Removing even one solar revolution from an epoch generally changes the phase of Venus.

Set $v=rw_0$. At the first pair the two equations $N=N'=0$ give
\[
 A=s+ud,\qquad B=-w_0d .
\]
At the second pair those same equations require
\[
 A\cos q-B\sin q=S-ug,\qquad A\sin q+B\cos q=w_0g.
\]
Reflection changes the signs of $B,v,q$ together, so the morning equations follow as well. The linear system has the explicit solution
\begin{align*}
 H&=g^2+d^2+2dg\cos q,\\
 u&=\frac{S(g+d\cos q)-s(d+g\cos q)}{H},&
 w_0&=\frac{(gs+dS)\sin q}{H}.
\end{align*}
The denominator is positive since $d,g,\cos q>0$. Direct interval evaluation gives $9.75499<H<9.75501$ and
\[
 \begin{aligned}
 0.00191571&\le u\le0.00191574, &0.02005953&\le v\le0.02005956,\\
 0.0201507&\le e\le0.0201510, &0.720393&\le k\le0.720394 .
 \end{aligned}
\]
The bounds here and at the endpoints follow by bracketing sine with its Taylor polynomials of degrees 15 and 17 and cosine with those of degrees 14 and 16, using rational bounds for $\pi$. One can evaluate at a nearby rational and add its argument error on either side, since both functions are $1$-Lipschitz. The supplement gives every interval step.

Equation (\ref{normal}) now certifies four strict peaks. As $u,v>0$, the angle between the two diameters is $\arccos(u/e)$. Comparing $u/e$ with $\sin(5.455\degr)$ and $\sin(5.465\degr)$ gives the claimed strict inequalities.
\end{proof}

\newpage
\section{The supremum is a right angle}
The integers in Section~4 set the size of the error. Allowing longer intervals between observations changes what is possible.

\begin{theorem}\label{dense}
Fix any irrational $r\in[0.60,0.65]$, $0<e_0<0.03$, $0.70<k_0<0.74$ and $0<\alpha<\pi/2$. For every $\varepsilon>0$ there is an orbit in the stated range with that rate and $|e-e_0|,|k-k_0|<\varepsilon$ on which two pairs of distinct magnitudes, all four strict peaks, give the same false diameter. Its error differs from $\alpha$ by less than $\varepsilon$. No two distinct magnitudes can give a perpendicular diameter, even at a rational rate.
\end{theorem}
For a fixed irrational rate the possible errors are therefore dense in $[0,\pi/2]$. Their supremum is a right angle, and it is not attained.

\begin{proof}
\emph{One equation for a peak.} Write $\zeta=v/r+iu$, $\omega=A+iB$ and $\theta=rt-E$. Then $V+iP=\omega e^{i\theta}$. When $F=0$, the equations $N=N'=0$ in (\ref{normal}) say $P=s+uD$ and $rV=vD$, which is the single complex equation
\begin{equation}\label{complexpeak}
 \omega e^{i\theta}=D\zeta+is .
\end{equation}
For the reflected morning peak at $T\equiv t$ modulo $2\pi$, put $\theta'=rT-E$. Reflection replaces $\omega$ by $\overline\omega$ and $\zeta$ by $-\overline\zeta$, so the condition is $\overline\omega e^{i\theta'}=-D\overline\zeta+is=-\overline{(D\zeta+is)}$. Given (\ref{complexpeak}), this holds if and only if
\begin{equation}\label{phasesum}
 \theta+\theta'\equiv\pi \pmod{2\pi}.
\end{equation}

\emph{The target.} Put $u_0=e_0\cos\alpha$, $v_0=e_0\sin\alpha$, $\zeta_0=v_0/r+iu_0$ and $\Delta(s)=\sqrt{4-3s^2}$. We first find two magnitudes that satisfy (\ref{energy}) with $F=0$, one with $D=\Delta$ and one with $D=-\Delta$. Let
\[
 g_\pm(s)=(s\pm u_0\Delta)^2+wv_0^2\Delta^2 ,\qquad 0.61\le s\le0.85 .
\]
Since $\Delta\le2$ and $w\le3$, at $s=0.61$ both functions are at most $0.67^2+3(0.06)^2<0.70^2$. At $s=0.85$ both are at least $0.79^2>0.74^2$. Continuity supplies an interior root of each equation $g_\pm(s)=k_0^2$. Call them $s_1^0$ and $s_2^0$, respectively. They differ since $g_+-g_-=4su_0\Delta>0$. Let $E_j^0=\arcsin s_j^0$, and let $D_1^0=\Delta(s_1^0)$ and $D_2^0=-\Delta(s_2^0)$.

\emph{Choosing the magnitudes.} Let $\tau(E)=\arctan(2\cot E)$, which decreases on $(0,\pi/2)$. The longitudes $\tau_1=\tau$ and $\tau_2=\tau+\pi$ satisfy $F(E,\tau_j(E))=0$, with $D>0$ for $j=1$ and $D<0$ for $j=2$. Take the evening and reflected morning epochs of pair $j$ to be
\[
 t_j=\tau_j(E_j)+2\pi a_j,\qquad T_j=\tau_j(E_j)+2\pi b_j,\qquad a_j,b_j\in\mathbb Z .
\]
With $n_j=a_j+b_j$, condition (\ref{phasesum}) becomes
\begin{equation}\label{magcond}
 \psi_j(E_j)+\pi rn_j\equiv\pi/2 \pmod\pi,\qquad \psi_j(E)=r\tau_j(E)-E .
\end{equation}
Each $\psi_j$ is continuous and strictly decreasing, so it maps any small interval about $E_j^0$ onto an interval of positive length. The subgroup $\mathbb Z+r\mathbb Z$ of $\mathbb R$ is dense. Otherwise it is cyclic, making the ratio of its elements $r$ and $1$ rational. Thus the numbers $\pi rn$ are dense modulo $\pi$. We can therefore choose $n_j$, and then $E_j$ as close to $E_j^0$ as we wish, so that (\ref{magcond}) holds exactly. Keep $E_1$ and $E_2$ close enough to their targets that $\sin E_1,\sin E_2>0.60$ and $E_1\ne E_2$.

\emph{Choosing the phases.} By the choice of $s_j^0$, the number $D_j^0\zeta_0+is_j^0$ has modulus $k_0$. Put $\eta_j=(D_j^0\zeta_0+is_j^0)/k_0$, which lies on the unit circle. The integer $n_j$ is now fixed, but $a_j$ is free, with $b_j=n_j-a_j$. The numbers $2\pi ra_j$ are dense modulo $2\pi$, so $a_j$ can be chosen to bring $e^{i\theta_j}$, where $\theta_j=rt_j-E_j$, as close to $\eta_j$ as we wish.

\emph{Solving for the orbit.} It remains to satisfy (\ref{complexpeak}) exactly for both pairs. Write $s_j=\sin E_j$ and $D_j=D(E_j,t_j)$. The equations
\[
 \omega e^{i\theta_j}-D_j\zeta=is_j,\qquad j=1,2,
\]
are linear in the complex unknowns $\omega,\zeta$, with determinant $D_1e^{i\theta_2}-D_2e^{i\theta_1}$. At the target values this determinant is
\[
 \frac{D_1^0(D_2^0\zeta_0+is_2^0)-D_2^0(D_1^0\zeta_0+is_1^0)}{k_0}
 =\frac{i(D_1^0s_2^0-D_2^0s_1^0)}{k_0}\ne0,
\]
since $D_1^0>0>D_2^0$. The target system is solved by $\omega=k_0$, $\zeta=\zeta_0$. By Cramer's rule the solution depends continuously on $e^{i\theta_j}$, $D_j$ and $s_j$ near the target. For choices close enough to it, $\omega$ and $\zeta$ are as near to $k_0$ and $\zeta_0$ as we wish. In particular $u,v>0$, the bounds of Section~2 hold, and $e$, $k$ and $\arctan(v/u)$ are within $\varepsilon$ of $e_0$, $k_0$ and $\alpha$.

Equations (\ref{complexpeak}) and (\ref{phasesum}) now hold exactly for both pairs on one orbit. Thus $N=N'=0$ at all four epochs, and Section~2 certifies four strict peaks. The magnitudes are distinct. Both midpoint diameters are horizontal, because $T_j\equiv t_j$ modulo $2\pi$, and the true axis makes the angle $\arctan(v/u)$ with them.

\emph{The right angle.} If the error is $\pi/2$, then $u=0$ and $v\ne0$. Equation (\ref{poly}) becomes $(px+q_0)^2=0$ with $p>0$. It has one root $x$, so only one magnitude can occur.
\end{proof}

\noindent\textit{What a near-perpendicular error costs.}
The bound in Section~3 forces the gap to zero with $u$, since $p$ stays away from zero and $\cos E\ge0.60$.

\medskip
\noindent\textit{Numerical illustration.}
Let $r=\sqrt2-0.78869$, $(n_1,n_2)=(-2079,1979)$ and $(a_1,a_2)=(0,2073)$. Taking the integer multiples of $\pi$ in (\ref{magcond}) to be $-1301$ and $1238$ after subtracting $\pi/2$ gives $e\simeq0.02076$, $k\simeq0.71929$ and an error of $89.8223\degr$. The two magnitudes are $45.8323\degr$ and $45.8490\degr$, only one arcminute apart. The epochs span about $2079$ model years. Theorem~\ref{counter} gives a shorter example with half a degree of separation. Neither construction estimates how often such coincidences arise in practice.
\section{What the additional observations test}
\par\medskip\begin{center}
\begin{tikzpicture}[x=.131cm,y=-.014cm,font=\footnotesize]
\foreach \dx/\num/\col in {0/1/sea,59/2/rust}{
 \begin{scope}[shift={(\dx,0)}]
 \node[\col,above] at (0,-13) {\textbf{Pair \num}};
 \foreach \y in {0,60,120,180}{
 \draw[slate!24] (-25,\y)--(25,\y);
 \node[left,slate] at (-25,\y) {$\y'$};}
 \draw[slate!40,dashed] (0,0)--(0,210);
 \foreach \x in {-20,-10,0,10,20}{\node[below,slate] at (\x,210) {$\x$};}
 \end{scope}}
\draw[sea,thick] plot coordinates {(-25.0000,91.63182) (-24.3750,87.53703) (-23.7500,83.51774) (-23.1250,79.57503) (-22.5000,75.70999) (-21.8750,71.92371) (-21.2500,68.21736) (-20.6250,64.59209) (-20.0000,61.04909) (-19.3750,57.58960) (-18.7500,54.21485) (-18.1250,50.92613) (-17.5000,47.72475) (-16.8750,44.61204) (-16.2500,41.58938) (-15.6250,38.65817) (-15.0000,35.81985) (-14.3750,33.07589) (-13.7500,30.42781) (-13.1250,27.87713) (-12.5000,25.42546) (-11.8750,23.07441) (-11.2500,20.82563) (-10.6250,18.68083) (-10.0000,16.64176) (-9.3750,14.71019) (-8.7500,12.88797) (-8.1250,11.17696) (-7.5000,9.57909) (-6.8750,8.09633) (-6.2500,6.73070) (-5.6250,5.48428) (-5.0000,4.35919) (-4.3750,3.35761) (-3.7500,2.48177) (-3.1250,1.73397) (-2.5000,1.11656) (-1.8750,0.63195) (-1.2500,0.28261) (-0.6250,0.07110) (0.0000,0.00000) (0.6250,0.07200) (1.2500,0.28984) (1.8750,0.65633) (2.5000,1.17437) (3.1250,1.84693) (3.7500,2.67705) (4.3750,3.66786) (5.0000,4.82256) (5.6250,6.14447) (6.2500,7.63696) (6.8750,9.30352) (7.5000,11.14771) (8.1250,13.17320) (8.7500,15.38376) (9.3750,17.78327) (10.0000,20.37569) (10.6250,23.16512) (11.2500,26.15576) (11.8750,29.35190) (12.5000,32.75799) (13.1250,36.37858) (13.7500,40.21835) (14.3750,44.28211) (15.0000,48.57479) (15.6250,53.10147) (16.2500,57.86738) (16.8750,62.87787) (17.5000,68.13846) (18.1250,73.65481) (18.7500,79.43274) (19.3750,85.47824) (20.0000,91.79745) (20.6250,98.39669) (21.2500,105.28245) (21.8750,112.46141) (22.5000,119.94042) (23.1250,127.72653) (23.7500,135.82696) (24.3750,144.24916) (25.0000,153.00076)};
\draw[sea,thick,dashed] plot coordinates {(-25.0000,201.05458) (-24.3750,189.32118) (-23.7500,178.04609) (-23.1250,167.21813) (-22.5000,156.82641) (-21.8750,146.86026) (-21.2500,137.30927) (-20.6250,128.16330) (-20.0000,119.41243) (-19.3750,111.04700) (-18.7500,103.05757) (-18.1250,95.43496) (-17.5000,88.17020) (-16.8750,81.25455) (-16.2500,74.67950) (-15.6250,68.43674) (-15.0000,62.51821) (-14.3750,56.91601) (-13.7500,51.62248) (-13.1250,46.63014) (-12.5000,41.93171) (-11.8750,37.52010) (-11.2500,33.38841) (-10.6250,29.52990) (-10.0000,25.93804) (-9.3750,22.60643) (-8.7500,19.52888) (-8.1250,16.69932) (-7.5000,14.11186) (-6.8750,11.76078) (-6.2500,9.64047) (-5.6250,7.74550) (-5.0000,6.07057) (-4.3750,4.61051) (-3.7500,3.36029) (-3.1250,2.31502) (-2.5000,1.46991) (-1.8750,0.82033) (-1.2500,0.36174) (-0.6250,0.08973) (0.0000,0.00000) (0.6250,0.08835) (1.2500,0.35071) (1.8750,0.78309) (2.5000,1.38162) (3.1250,2.14250) (3.7500,3.06206) (4.3750,4.13671) (5.0000,5.36293) (5.6250,6.73732) (6.2500,8.25654) (6.8750,9.91734) (7.5000,11.71655) (8.1250,13.65109) (8.7500,15.71793) (9.3750,17.91415) (10.0000,20.23686) (10.6250,22.68327) (11.2500,25.25065) (11.8750,27.93633) (12.5000,30.73771) (13.1250,33.65225) (13.7500,36.67747) (14.3750,39.81095) (15.0000,43.05033) (15.6250,46.39330) (16.2500,49.83761) (16.8750,53.38106) (17.5000,57.02149) (18.1250,60.75682) (18.7500,64.58500) (19.3750,68.50401) (20.0000,72.51190) (20.6250,76.60677) (21.2500,80.78675) (21.8750,85.05000) (22.5000,89.39476) (23.1250,93.81927) (23.7500,98.32183) (24.3750,102.90078) (25.0000,107.55449)};
\begin{scope}[shift={(59,0)}]
\draw[rust,thick] plot coordinates {(-25.0000,110.53983) (-24.3750,105.75262) (-23.7500,101.04257) (-23.1250,96.41133) (-22.5000,91.86064) (-21.8750,87.39222) (-21.2500,83.00789) (-20.6250,78.70945) (-20.0000,74.49879) (-19.3750,70.37782) (-18.7500,66.34850) (-18.1250,62.41283) (-17.5000,58.57287) (-16.8750,54.83071) (-16.2500,51.18850) (-15.6250,47.64845) (-15.0000,44.21280) (-14.3750,40.88385) (-13.7500,37.66397) (-13.1250,34.55557) (-12.5000,31.56113) (-11.8750,28.68316) (-11.2500,25.92428) (-10.6250,23.28714) (-10.0000,20.77445) (-9.3750,18.38901) (-8.7500,16.13367) (-8.1250,14.01135) (-7.5000,12.02507) (-6.8750,10.17789) (-6.2500,8.47296) (-5.6250,6.91351) (-5.0000,5.50285) (-4.3750,4.24438) (-3.7500,3.14158) (-3.1250,2.19800) (-2.5000,1.41732) (-1.8750,0.80328) (-1.2500,0.35973) (-0.6250,0.09062) (0.0000,0.00000) (0.6250,0.09202) (1.2500,0.37095) (1.8750,0.84116) (2.5000,1.50713) (3.1250,2.37347) (3.7500,3.44492) (4.3750,4.72630) (5.0000,6.22262) (5.6250,7.93897) (6.2500,9.88060) (6.8750,12.05290) (7.5000,14.46139) (8.1250,17.11175) (8.7500,20.00981) (9.3750,23.16154) (10.0000,26.57309) (10.6250,30.25077) (11.2500,34.20104) (11.8750,38.43055) (12.5000,42.94614) (13.1250,47.75479) (13.7500,52.86371) (14.3750,58.28028) (15.0000,64.01208) (15.6250,70.06689) (16.2500,76.45269) (16.8750,83.17768) (17.5000,90.25026) (18.1250,97.67907) (18.7500,105.47296) (19.3750,113.64100) (20.0000,122.19252) (20.6250,131.13704) (21.2500,140.48437) (21.8750,150.24453) (22.5000,160.42781) (23.1250,171.04471) (23.7500,182.10603) (24.3750,193.62280) (25.0000,205.60630)};
\draw[rust,thick,dashed] plot coordinates {(-25.0000,156.58824) (-24.3750,147.63801) (-23.7500,139.02410) (-23.1250,130.73876) (-22.5000,122.77443) (-21.8750,115.12374) (-21.2500,107.77953) (-20.6250,100.73483) (-20.0000,93.98285) (-19.3750,87.51698) (-18.7500,81.33079) (-18.1250,75.41803) (-17.5000,69.77261) (-16.8750,64.38860) (-16.2500,59.26024) (-15.6250,54.38192) (-15.0000,49.74819) (-14.3750,45.35372) (-13.7500,41.19335) (-13.1250,37.26205) (-12.5000,33.55493) (-11.8750,30.06722) (-11.2500,26.79429) (-10.6250,23.73162) (-10.0000,20.87483) (-9.3750,18.21965) (-8.7500,15.76190) (-8.1250,13.49755) (-7.5000,11.42264) (-6.8750,9.53335) (-6.2500,7.82594) (-5.6250,6.29677) (-5.0000,4.94229) (-4.3750,3.75906) (-3.7500,2.74373) (-3.1250,1.89301) (-2.5000,1.20372) (-1.8750,0.67276) (-1.2500,0.29710) (-0.6250,0.07381) (0.0000,0.00000) (0.6250,0.07289) (1.2500,0.28974) (1.8750,0.64791) (2.5000,1.14480) (3.1250,1.77789) (3.7500,2.54473) (4.3750,3.44291) (5.0000,4.47010) (5.6250,5.62401) (6.2500,6.90243) (6.8750,8.30319) (7.5000,9.82417) (8.1250,11.46332) (8.7500,13.21861) (9.3750,15.08809) (10.0000,17.06985) (10.6250,19.16200) (11.2500,21.36274) (11.8750,23.67027) (12.5000,26.08287) (13.1250,28.59883) (13.7500,31.21650) (14.3750,33.93427) (15.0000,36.75055) (15.6250,39.66381) (16.2500,42.67253) (16.8750,45.77525) (17.5000,48.97053) (18.1250,52.25697) (18.7500,55.63319) (19.3750,59.09786) (20.0000,62.64966) (20.6250,66.28732) (21.2500,70.00958) (21.8750,73.81522) (22.5000,77.70305) (23.1250,81.67189) (23.7500,85.72060) (24.3750,89.84807) (25.0000,94.05320)};
\end{scope}
\node at (29.5,264) {Days from each peak};
\end{tikzpicture}
\figcap{4}{Elongation lost from each maximum, in minutes of arc. Evening is solid, morning dashed. Each curve uses its own epoch as day zero, with 365.25 days per model year. The peak heights agree within each pair, but the shapes around the peaks differ.}
\end{center}\par\medskip

The four epochs span about 150 model years. The rate gives five turns in just under eight years \cite[V.1]{C}. Equality fixes the height and the vanishing of the first derivative. The curvature depends on the relative motion at each epoch. The slopes in Proposition~\ref{trend} compare possible peak heights at different longitudes. They cannot be read off these four horizontal tangents.

\medskip
\noindent\textit{A check from V.21.}
After finding the line, Copernicus uses observations near its ends to distinguish the apsides and estimate the radii \cite[V.20--21]{C}. For axial tangencies of magnitudes $a,b$ the simple eccentric gives $(1+e)\sin a=(1-e)\sin b=k$, whence
\[
 \widehat e=\frac{\sin b-\sin a}{\sin b+\sin a},\qquad
 \widehat k=\frac{2\sin a\sin b}{\sin b+\sin a}.
\]
The angles $44\degr48'$ and $47\degr16'$ give $208$ and $7193$ per $10{,}000$ after rounding.

\newpage
Apply this check to the false line of Theorem~\ref{counter}. The orbit need not have two more peaks at the exact axial longitudes. As a diagnostic, evaluate the \emph{envelopes} there using (\ref{energy}) for the reflected morning at $0$ and the evening at $\pi$. This gives $a\simeq43.615\degr$, $b\simeq43.811\degr$ and estimates of $18$ and $6910$ per $10{,}000$. Inserting the unrounded estimates as $(u,v,k)=(\widehat e,0,\widehat k)$ in (\ref{energy}) at the first evening longitude predicts $43.49\degr$ instead of $45.69\degr$. The discrepancy exceeds two degrees. The simple eccentric alone predicts $43.58\degr$. Further measurements could therefore expose the false solution. The counterexample concerns the midpoint inference.

\section{The rule and its critics}
Rheticus gave Copernicus a book printed by Petreius at Nuremberg in 1534. In it the Latin astronomy of J\=abir ibn Aflah follows Peter Apian's \emph{Instrumentum primi mobilis}. Rheticus's dedication survives on the \scan{0003}{title page} of the Uppsala copy, bound with Witelo's \emph{Perspectiva} of 1535 \cite[no.~147]{B}, \cite{U}. On \scan{0043}{J\=abir's first page}, above \emph{Liber primus}, a reader added \emph{Egregii calumniatoris Ptolemaei}, “of a distinguished detractor of Ptolemy” \cite[fig.~5]{M}.

The key sentence on \scan{0098}{p.~110} is underlined at its opening. J\=abir says Ptolemy took the implication to be reversible. The margin reads \emph{Reprehendit Ptolomeum}, “He criticises Ptolemy.” A few lines below, J\=abir replies \emph{hoc autem est ex eis quae non conuertuntur}, “but this is one of those that do not convert” \cite[p.~110]{G}. Infinitely many pairs can have equal elongations without the apogee bisecting the intervening arc.

\par\vspace{\baselineskip}
\noindent\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}
\clip (-.49\linewidth,-.127\linewidth) rectangle (.49\linewidth,.127\linewidth);
\node[overlay,inner sep=0pt,rotate=2.18] at (0,0) {\includegraphics[width=.994\linewidth]{Geber110.png}};
\end{tikzpicture}\par\vspace{7pt}
\begin{tikzpicture}
\clip (-.49\linewidth,-.078\linewidth) rectangle (.49\linewidth,.078\linewidth);
\node[overlay,inner sep=0pt,rotate=-1.16] at (0,0) {\includegraphics[width=.998\linewidth]{Geber113.png}};
\end{tikzpicture}
\figcap{5}{Two margins of the Uppsala copy. Above, the note at left accompanies the underlined \emph{Et aestimauit Ptolomeus} on p.~110. Below, the symbols for Mercury and Venus appear at right on p.~113. Details from Uppsala University Library, Copernicana~8, \scan{0098}{image 98} and \scan{0099}{image 99}, public domain.}
\end{minipage}
\par\vspace{\baselineskip}

Underlining across \scan{0099}{pp.~112--113} marks J\=abir's verdict. He accepts the two apogees but says Ptolemy obtained the result \emph{per accidens, non essentialiter}, “by accident, not essentially.” The next lines place the apogee of Venus at $25\degr$ of Taurus. V.20 gives the same place after adding $6\degr40'$ for precession to $48\degr20'$ \cite[f.~160v]{C}. Beside them we read \emph{Longitudines longiores} \mercurysign\ \& \venussign\ \emph{[iuxta] Ptolomeum}, “The apogees of Mercury and Venus according to Ptolemy.” We follow Prowe's expansion tentatively \cite[p.~410]{Pr}. A similar abbreviation precedes J\=abir's Latin name in the note on \scan{0101}{p.~117}.

\newpage
\noindent\textit{Whose marks?}
Prowe attributed the notes to Copernicus and took the word \emph{calumniatoris} to express disapproval of J\=abir's polemic \cite[pp.~409--410]{Pr}. The 1914 inventory records a few marginal notes in Copernicus's hand in this volume, without assigning each mark separately \cite[p.~98]{B}. The Uppsala catalogue points to Czartoryski \cite[p.~367]{Cz}. Goddu's list of revisions skips this volume, no.~6 \cite[pp.~221--222]{Go}. That silence cannot authenticate a particular note.

In the scans the first inscription appears black, the two marginal notes brown and the underlining across pp.~112--113 reddish. These marks need not represent one reader or one sitting. If Copernicus annotated the passage after receiving the book, he did so between Rheticus's arrival in May 1539 and his own death in May 1543. Printing was complete by March 1543 \cite[pp.~30--31, 37--38]{Wo}. We cannot place his reading before publication. V.20 offers a second pair without answering the objection.

\medskip
\noindent\textit{Which pair is more informative?}
J\=abir warns that apparent equality is unreliable when elongations change slowly. He calls a pair \emph{contrary} when the changes are appreciable and opposite \cite[pp.~111--112]{G}, \cite[pp.~216--224]{S}. For Venus he identifies the morning and evening arcs $ab,ad$ as contrary and $bg,gd$ as noncontrary. The longitudes of the first pair lie about $71\degr$ on either side of the proposed apogee. Those of the second lie about $143\degr$ on either side, in the quadrants adjoining perigee.

\par\medskip\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
Observations (AD) & 132/140 & 127/136\\
J\=abir's classification & Contrary & Noncontrary\\
\midrule
Mean Sun, evening & $337\degr41'$ & $265\degr00'$\\
Mean Sun, morning & $119\degr00'$ & $191\degr13'$\\
Common elongation $E$ & $47\degr15'$ & $47\degr32'$\\
Midpoint line (modulo $180\degr$) & $48\degr20'30''$ & $48\degr06'30''$\\
Evening lead & $218.68\degr$ & $73.78\degr$\\
Required lead, two circles & $123.18\degr$ & $122.71\degr$\\
Required lead, simple eccentric & $85.50\degr$ & $84.93\degr$\\
\midrule
Mismatch after $10\degr$ rotation, two circles & $43.2'$ & $25.0'$\\
Mismatch after $10\degr$ rotation, simple eccentric & $33.1'$ & $3.7'$\\
\bottomrule
\end{tabular}
\par\vspace{7pt}\noindent\begin{minipage}{.96\linewidth}\small\textsc{Table 1.} Years follow Jones \cite[p.~167]{J2}. The 1543 edition gives 142 for 140 and 119 for 127 \cite[f.~160v]{C}. Angles follow V.20 \cite[pp.~328--330]{Z}, taking $119\degr$ literally. For the last two rows the reference end of each diameter is the one near $48\degr$. Set $t$ equal to half the lead plus $180\degr$, $u=e\cos10\degr$, $v=e\sin10\degr$. Solve (\ref{energy}) with each sign of $v$, using $e=0.0208$, $k=0.7193$, $r=0.62552$ and $w=1/r^2$. The entries are absolute differences.\end{minipage}
\end{center}\par\medskip

J\=abir's contrary pair is the stronger test. For a $10\degr$ rotation the mismatch is $43.2'$ against $25.0'$ in the two-circle model and $33.1'$ against $3.7'$ in the simple eccentric. His quadrant test and the local slope test in Proposition~\ref{trend} use different information.

Neither lead meets the exceptional condition. Each pair alone, if exact and realised in the model, fixes its line. The lines differ by $14'$. The first print gives \textsc{xliii} for the second midpoint near Taurus, alongside $228\degr20'$ for its opposite. Zeller and Zeller read \textsc{xlviii} \cite[p.~329, apparatus to line~36]{Z}. The $14'$ comes from the solar longitudes alone. The rounded data cannot all hold exactly on one orbit. Jones challenges the identification of the observations as maxima \cite[pp.~332--338]{J}, \cite[p.~167]{J2}. See also \cite[X.1]{P}, \cite{Sw,N}.

Mancha credits Sawyer with rediscovering the converse error in 1977 \cite[p.~97, n.~3]{Ma}, \cite{W}. J\=abir showed how infinitely many midpoints could mislead. We count magnitudes for \emph{one} false diameter on one orbit. Two can give an error arbitrarily close to $90\degr$. Three force the true line.

\newpage
\noindent\textit{Verification.} In the companion ZIP (Zenodo, \href{https://doi.org/10.5281/zenodo.25770233}{10.5281/zenodo.25770233}), \texttt{Venus.lean} and \texttt{Density.lean} contain the Lean~4 proofs. \texttt{Venus.timed\_three} and \mbox{\texttt{Venus.sharp}} prove Theorems~\ref{limit} and \ref{counter} for moving peaks. \texttt{Venus.density} and \texttt{Venus.perpendicular} prove Theorem~\ref{dense}. \texttt{Venus.lead} and \texttt{Venus.classification} give Proposition~\ref{trend} for $-G_t/G_E$. Its interpretation uses the implicit function theorem. Numerical checks are separate. To recheck the proofs, unpack the archive and run \texttt{bash Verify.sh}.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}
\linespread{1.02}\selectfont


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{B} E. Barwi\'nski, L. Birkenmajer and J. {\L}o\'s, \href{https://books.google.com/books?id=Vb27AAAAIAAJ\&pg=PA98}{\emph{Sprawozdanie z poszukiwa\'n w Szwecyi dokonanych z ramienia Akademii Umiej\k{e}tno\'sci}}, Akademia Umiej\k{e}tno\'sci, Krak\'ow, 1914, p.~98, no.~147 (L.~B.).
\bibitem{C} N. Copernicus, \href{https://doi.org/10.3931/e-rara-420}{\emph{De revolutionibus orbium coelestium libri VI}}, Petreius, Nuremberg, 1543, V.1, 20--23. ETH-Bibliothek Z\"urich, Rar 1370, V.20, \href{https://www.e-rara.ch/download/webcache/1000/124386}{f.~160r} and \href{https://www.e-rara.ch/download/webcache/1000/124387}{f.~160v}. Latin spelling normalised, translations ours.
\bibitem{Z} N. Copernicus, \emph{De revolutionibus}, ed. F. and C. Zeller, Nicolaus Copernicus Gesamtausgabe II, Oldenbourg, Munich, 1949, pp.~328--331.
\bibitem{Cz} P. Czartoryski, The library of Copernicus, in \emph{Science and History: Studies in Honor of Edward Rosen}, Studia Copernicana XVI, 1978, 355--396.
\bibitem{G} Geber (J\=abir ibn Aflah), \emph{De astronomia libri IX}, printed with P. Apianus, \emph{Instrumentum primi mobilis}, Petreius, Nuremberg, 1534. Transcription by L. Jirou\v{s}kov\'a, \href{https://ptolemaeus.badw.de/print/73/91/text/1}{\emph{Ptolemaeus Arabus et Latinus}}. Book VII, pp.~110--113. Latin abbreviations expanded.
\bibitem{Go} A. Goddu, \href{https://doi.org/10.3406/scrip.2004.3878}{Copernicus's annotations: Revisions of Czartoryski's “Copernicana”}, \emph{Scriptorium} \textbf{58} (2004), 202--226.
\bibitem{J} A. Jones, Interpolated observations and historical observational records in Ptolemy's astronomy, in J. M. Steele (ed.), \emph{The Circulation of Astronomical Knowledge in the Ancient World}, Brill, Leiden, 2016, ch.~10.
\bibitem{J2} A. Jones, \href{https://doi.org/10.5281/zenodo.3975737}{Limits of observation and pseudoempirical arguments in Ptolemy's \emph{Harmonics} and \emph{Almagest}}, in A. Jones and C. C. Carman (eds.), \href{https://doi.org/10.5281/zenodo.3928498}{\emph{Instruments -- Observations -- Theories: Studies in the History of Astronomy in Honor of James Evans}}, 2020, 147--175.
\bibitem{L} C. M. Linton, \emph{From Eudoxus to Einstein}, Cambridge Univ. Press, 2004, ch.~5.
\bibitem{Ma} J. L. Mancha, \href{https://ircps.org/wp-content/uploads/2021/04/Aestimatio_vol-06.pdf\#page=107}{review of J. Sams\'o, \emph{Astronomy and Astrology in al-Andalus and the Maghrib}}, \emph{Aestimatio} \textbf{6} (2009), 95--104.
\bibitem{M} \'E. Mehl, L'ombre de la science arabe : dans les marges de la biblioth\`eque de Copernic, \emph{La Revue de la BNU} \textbf{22} (2020), 72--83.
\bibitem{Pr} L. Prowe, \emph{Nicolaus Coppernicus}, I, part 2, Weidmann, Berlin, 1883, pp.~409--410, reporting M. Curtze, \emph{Reliquiae Copernicanae}, Teubner, Leipzig, 1875, pp.~37--38.
\bibitem{P} Ptolemy, \emph{Ptolemy's Almagest}, trans. G. J. Toomer, Duckworth, London, 1984, IX.7, X.1--3.
\bibitem{S} J. Sams\'o, \href{https://diposit.ub.edu/dspace/bitstream/2445/69640/1/522287.pdf}{Ibn al-Haytham and J\=abir b. Aflah's criticism of Ptolemy's determination of the parameters of Mercury}, \emph{Suhayl} \textbf{2} (2001), 199--225.
\bibitem{W} F. W. Sawyer III, On Ptolemy's determination of the apsidal line for Venus, appendix to B. R. Goldstein, Remarks on Ptolemy's equant model in Islamic astronomy, in Y. Maeyama and W. G. Saltzer (eds.), \emph{Prismata}, Steiner, Wiesbaden, 1977, 165--181 (combined).
\bibitem{Sw} N. M. Swerdlow, Ptolemy's theory of the inferior planets, \emph{Journal for the History of Astronomy} \textbf{20} (1989), 29--60.
\bibitem{N} N. M. Swerdlow and O. Neugebauer, \emph{Mathematical Astronomy in Copernicus's De Revolutionibus}, 2 parts, Springer, New York, 1984.
\bibitem{U} Uppsala University Library, \href{https://www.alvin-portal.org/alvin/view.jsf?pid=alvin-record:111083}{Copernicana 8}, Alvin 111083, images \scan{0003}{3}, \scan{0043}{43}, \scan{0098}{98}, \scan{0099}{99} and \scan{0101}{101}.
\bibitem{Wo} J. W{\l}odarczyk, Introduction, in G. J. Rheticus, \emph{Narratio prima}, University of Warsaw Press, 2015.
\end{thebibliography}
\end{document}